\documentclass[10pt]{amsart}
\usepackage[letterpaper,margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{needspace}
\usepackage[hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{definition}
\newtheorem{conjecture}[theorem]{Conjecture}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}

\newcommand{\C}{\mathbb C}
\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}
\newcommand{\F}{\mathbb F}
\newcommand{\G}{\mathbf G}
\newcommand{\Hh}{\mathbf H}
\newcommand{\B}{\mathbf B}
\newcommand{\T}{\mathbf T}
\DeclareMathOperator{\GL}{GL}
\DeclareMathOperator{\SL}{SL}
\DeclareMathOperator{\Hom}{Hom}

\DeclareMathOperator{\Ind}{Ind}
\DeclareMathOperator{\diag}{diag}

\title[A counterexample for Gelfand pairs]{A counterexample to a folklore conjecture on Gelfand pairs}
\author{Rui Chen}
\email{rchen69@jhu.edu}
\author{Jiewen Wang}
\email{wan-jw16@tsinghua.org.cn}
\date{}
\hypersetup{pdftitle={A counterexample to a folklore conjecture on Gelfand pairs},
pdfauthor={Rui Chen, Jieweng Wang}}

\begin{document}
\begin{abstract}
We construct a connected symmetric pair over $\Q_5$ for which every
irreducible unramified principal series has at most one invariant linear
form, whereas an explicit irreducible admissible representation has exactly
two. The ambient group is the subgroup of $\GL_2\times\GL_2$ defined by
$\det(g_1)\det(g_2)=1$, and the symmetric subgroup is a twisted diagonal
copy of $\SL_2$. The construction uses the two constituents of the
restriction to $\SL_2(\Q_5)$ of a quadratic principal series of
$\GL_2(\Q_5)$. It gives a counterexample to the formulation of a folklore
conjecture on Gelfand pairs recorded by Aizenbud and Sayag in terms of
generic unramified principal series.
\end{abstract}
\maketitle

\section{Introduction and the symmetric pair}

For a locally compact totally disconnected group $G$ and a closed subgroup
$H$, write
\[
 m_H(\pi)=\dim_{\C}\Hom_H(\pi,\C).
\]
All representations in this paper are smooth complex representations;
$\pi^\vee$ denotes the smooth contragredient. We call $(G,H)$ a
\emph{Gelfand pair} if $m_H(\pi)\leq 1$ for every irreducible admissible
representation $\pi$ of $G$. A representation is $H$-distinguished if
$m_H(\pi)>0$.

Aizenbud and Sayag record the following folklore assertion
\cite[Conjecture I]{AS2015}, which we paraphrase here.
\begin{conjecture}\label{conj:folklore}
For a spherical pair $\Hh\subset\G$ over a non-Archimedean local field,
generic multiplicity one among the $H$-distinguished irreducible unramified
principal series implies that $(G,H)$ is a Gelfand pair.
\end{conjecture}
Here $G=\G(k)$ and $H=\Hh(k)$. By an \emph{irreducible unramified principal
series} we mean a full normalized induction from an unramified character
of a Borel subgroup that is irreducible. This is distinct from an arbitrary
irreducible subquotient of a reducible unramified induction. We prove
multiplicity one for every distinguished irreducible full unramified
principal series in our example, so no choice of a generic subset within
that class is needed. We also describe an explicit nonempty generic family.

Set $k=\Q_5$, let $v_5(5)=1$, and normalize $|5|=5^{-1}$. Define the
split algebraic group
\begin{equation}\label{eq:G}
 \G=\{(g_1,g_2)\in\GL_2\times\GL_2:
                 \det(g_1)\det(g_2)=1\}.
\end{equation}
Put $t=\diag(5,1)$ and define a $k$-involution by
\[
 \theta(g_1,g_2)=(tg_2t^{-1},t^{-1}g_1t),
 \qquad \Hh=(\G^\theta)^\circ.
\]
Throughout the paper,
\begin{equation}\label{eq:H}
 G=\G(k),\qquad S=\SL_2(k),\qquad N=S\times S,\qquad
 H=\Hh(k)=\{(tst^{-1},s):s\in S\}.
\end{equation}

\Needspace{12\baselineskip}
\begin{theorem}\label{thm:main}
The group $\G$ is connected, split and reductive, and $\Hh\subset\G$ is
a connected symmetric spherical pair. It has the following properties.
\begin{enumerate}
\item Every irreducible unramified principal series $\pi$ of $G$ satisfies
$m_H(\pi)\leq1$. There is a nonempty family of such representations with
$m_H(\pi)=1$.
\item There is an explicit irreducible admissible representation $\Pi$ of
$G$ with $m_H(\Pi)=2$.
\end{enumerate}
Consequently, $(G,H)$ is not a Gelfand pair and gives a counterexample to
Conjecture~\ref{conj:folklore} in the formulation above.
\end{theorem}

\section{Rank-one facts and restriction to the derived group}

For smooth characters $\alpha,\beta$ of $k^\times$ write
\[
 R(\alpha,\beta)=\Ind_{B_2(k)}^{\GL_2(k)}(\alpha\otimes\beta),
 \qquad I(\chi)=\Ind_{B_S}^{S}(\chi),
\]
where both inductions are normalized, $B_S=B_2(k)\cap S$, and
$\chi(\diag(a,a^{-1}))=\chi(a)$. Restriction of functions gives
\begin{equation}\label{eq:restriction}
 R(\alpha,\beta)|_S\simeq I(\alpha\beta^{-1}).
\end{equation}
Indeed, $\GL_2(k)=B_2(k)S$, and the square root of the Borel modulus
restricts to the square root of the modulus of $B_S$.

We use the usual rank-one principal-series facts. For $\GL_2(k)$,
$R(\alpha,\beta)$ is irreducible unless
$\alpha\beta^{-1}=|\cdot|^{\pm1}$, and two irreducible such inductions
are isomorphic exactly when their inducing unordered pairs of characters
agree; see \cite[Section 4.5]{Bump1997}. For unramified $\chi$, the
representation $I(\chi)$ is irreducible exactly when
\begin{equation}\label{eq:exceptions}
 \chi\notin\{|\cdot|,|\cdot|^{-1},\eta\},
 \qquad \eta(x)=(-1)^{v_5(x)}.
\end{equation}
This includes the irreducibility of $I(1)$; see
\cite[Corollaries 9.3.3 and 9.4.6]{Casselman1993}.
For irreducible unramified $I(\chi)$ and $I(\psi)$ one has
\begin{equation}\label{eq:iso}
 I(\chi)^\vee\simeq I(\chi^{-1}),\qquad
 I(\chi)\simeq I(\psi)\ \Longleftrightarrow\
 \psi\in\{\chi,\chi^{-1}\}.
\end{equation}
The forward implication in the second assertion follows by comparing
normalized Jacquet modules, whose semisimplifications have characters
$\chi,\chi^{-1}$. The reverse implication is the rank-one intertwining
isomorphism. These are also part of the calculation in
\cite[Section 9]{Casselman1993}.

For a representation $U$ of $S$ and $g\in\GL_2(k)$, set
$U^g(s)=U(gsg^{-1})$. In particular, any restriction
$U=R(\alpha,\beta)|_S$ satisfies $U^g\simeq U$, with intertwiner supplied
by $R(\alpha,\beta)(g)$.

\Needspace{10\baselineskip}
\begin{lemma}\label{lem:quadratic}
Let $\psi$ be a nontrivial quadratic character of $k^\times$. Then
$R_\psi=R(1,\psi)$ is irreducible and
\[
 R_\psi|_S=W_+\oplus W_-,
\]
where $W_+$ and $W_-$ are nonisomorphic irreducible admissible
representations of $S$. The operator $R_\psi(g)$ preserves both
constituent subspaces if $\psi(\det g)=1$ and exchanges them if
$\psi(\det g)=-1$. The same assertion holds for the corresponding
dual subspaces in $R_\psi^\vee$.
\end{lemma}
\begin{proof}
The $\GL_2$ irreducibility criterion applies because a nontrivial
quadratic character is not $|\cdot|^{\pm1}$. Let $Z$ be the center of
$\GL_2(k)$ and put $L=ZS$. Then
\[
 L=\{g:\det g\in(k^\times)^2\},\qquad
 \GL_2(k)/L\simeq k^\times/(k^\times)^2,
\]
so $L$ is open and normal with finite abelian quotient. Since $Z$ acts
by scalars, the $L$-invariant subspaces and intertwiners of $R_\psi$
are exactly the $S$-invariant ones. Finite-index Clifford theory
\cite[Lemma 2.1]{GK1982} gives a finite semisimple restriction with
$r$ distinct constituents of a common multiplicity $e$, and
\begin{equation}\label{eq:clifford}
 e^2r=\#\{\mu:\mu^2=1,\
           R_\psi\otimes(\mu\circ\det)\simeq R_\psi\}.
\end{equation}
By the classification of irreducible $\GL_2$ principal series,
a self-twist in \eqref{eq:clifford} is equivalent to
\[
 \{\mu,\psi\mu\}=\{1,\psi\}.
\]
The two solutions are $\mu=1$ and $\mu=\psi$. Thus $e^2r=2$, which
forces $e=1$ and $r=2$. The stabilizer of either constituent is the
intersection of the kernels of these self-twists
\cite[Corollary 2.2]{GK1982}, namely $\ker(\psi\circ\det)$.
This proves the preservation and exchange assertions. Passing to the
contragredient preserves this permutation of the two subspaces.
\end{proof}

\begin{lemma}\label{lem:period}
For smooth admissible representations $U_1,U_2$ of $S$, with the action
of $H$ on $U_1\boxtimes U_2$ induced by \eqref{eq:H}, there is a natural
isomorphism
\begin{equation}\label{eq:period}
 \Hom_H(U_1\boxtimes U_2,\C)
 \simeq\Hom_S(U_1^t,U_2^\vee).
\end{equation}
\end{lemma}
\begin{proof}
An invariant bilinear form $b$ corresponds to the map
$u\mapsto b(u,-)$. If an open subgroup fixes $u$ under $U_1^t$,
invariance implies that it fixes $b(u,-)$ in the dual of $U_2$.
Thus the map takes values in the smooth contragredient. The invariance
identity is exactly $S$-equivariance, and the construction is reversible.
\end{proof}

\section{Multiplicity one for irreducible unramified principal series}

Every unramified character $\lambda$ of $T=\T(k)$, where $\T$ is the
diagonal torus in $\G$, extends to an unramified character
$(\alpha_1\otimes\beta_1)\boxtimes(\alpha_2\otimes\beta_2)$ of the
diagonal torus of $\GL_2\times\GL_2$. For example, write an element of
$T$ as
\[
 \bigl(\diag(a,b),\diag(c,(abc)^{-1})\bigr).
\]
An unramified character in the three independent coordinates $a,b,c$
extends by taking $\beta_2=1$. If
$\widetilde G=\GL_2(k)\times\GL_2(k)$ and
$\widetilde B=B_2(k)\times B_2(k)$, then
$\widetilde G=\widetilde B G$ and the Borel moduli agree on
$B=\B(k)$. Consequently
\begin{equation}\label{eq:pi}
 \pi(\lambda):=\Ind_B^G(\lambda)
 \simeq (R_1\boxtimes R_2)|_G,\qquad
 R_j=R(\alpha_j,\beta_j).
\end{equation}
Set $\chi_j=\alpha_j\beta_j^{-1}$ and $U_j=I(\chi_j)$. Then
\begin{equation}\label{eq:Nrestriction}
 \pi(\lambda)|_N\simeq U_1\boxtimes U_2.
\end{equation}

\begin{proposition}\label{prop:unram}
If $\pi(\lambda)$ is irreducible, then $m_H(\pi(\lambda))\leq1$.
\end{proposition}
\begin{proof}
First, each $R_j$ must be irreducible: a nonzero proper invariant
subspace in one factor would give such a subspace in
$(R_1\boxtimes R_2)|_G$. Hence $\chi_j\neq|\cdot|^{\pm1}$.

If neither $\chi_j$ equals $\eta$, both $U_j$ are irreducible by
\eqref{eq:exceptions}. Since $U_1^t\simeq U_1$, Lemma~\ref{lem:period}
and Schur's lemma give the required bound.

Suppose exactly one of the characters equals $\eta$. The corresponding
$U_j=I(\eta)$ is a direct sum of two nonisomorphic irreducibles by
Lemma~\ref{lem:quadratic}, and the other $U_j$ is irreducible.
No constituent of $I(\eta)$ is isomorphic to the other $U_j$ or its
contragredient. Indeed, the semisimplified normalized Jacquet module
of $I(\eta)$ is $\eta\oplus\eta$, whereas that of the other $U_j$
has characters $\chi_j,\chi_j^{-1}$, neither equal to $\eta$.
Exactness of the Jacquet functor rules out such an isomorphism.
Conjugation by $t$ only permutes the constituents of $I(\eta)$.
It follows from \eqref{eq:period} that $m_H(\pi(\lambda))=0$.

Finally suppose $\chi_1=\chi_2=\eta$. Write
$R_j=R(\eta,1)\otimes(\beta_j\circ\det)$ and choose the two
constituent subspaces $U_j^+,U_j^-$ of its restriction to $S$.
Lemma~\ref{lem:quadratic} applies, since
$R(\eta,1)\simeq R(1,\eta)$; a scalar twist does not change the
permutation of subspaces. For $(g_1,g_2)\in G$ one has
$\eta(\det g_1)=\eta(\det g_2)$. Thus
\[
 (U_1^+\boxtimes U_2^+)\oplus(U_1^-\boxtimes U_2^-),\qquad
 (U_1^+\boxtimes U_2^-)\oplus(U_1^-\boxtimes U_2^+)
\]
are complementary nonzero $G$-stable subspaces of $\pi(\lambda)$.
This contradicts irreducibility and excludes the last case.
\end{proof}

\begin{proposition}\label{prop:generic}
If $\chi_1$ and $\chi_2$ both avoid the three characters in
\eqref{eq:exceptions}, then $\pi(\lambda)$ is irreducible and
\begin{equation}\label{eq:generic}
 m_H(\pi(\lambda))=
 \begin{cases}
 1,&\chi_2=\chi_1\text{ or }\chi_1^{-1},\\
 0,&\text{otherwise}.
 \end{cases}
\end{equation}
\end{proposition}
\begin{proof}
The restriction \eqref{eq:Nrestriction} is an irreducible representation
of the product $N$, because both factors are irreducible admissible
representations. Any $G$-invariant subspace is $N$-invariant, so
$\pi(\lambda)$ is irreducible. Formula~\eqref{eq:generic} follows from
\eqref{eq:period}, \eqref{eq:iso}, and Schur's lemma.
\end{proof}

For completeness, the parameters have a concrete algebraic description.
Two extensions of $\lambda$ in \eqref{eq:pi} differ by the same
unramified determinant character in both factors, so the ratios
$\chi_1,\chi_2$ are independent of the extension. The unramified
parameter torus is $(\C^\times)^3$, with coordinates
$z_1=\chi_1(5)$, $z_2=\chi_2(5)$ and a third independent coordinate.
On the open set $z_1,z_2\notin\{5^{-1},5,-1\}$, the distinguished
locus is precisely
\[
 z_2=z_1\quad\text{or}\quad z_2=z_1^{-1}.
\]
The open set meets each of these two subtori densely. For example,
$z_1=z_2=2$ gives an irreducible distinguished principal series.
This verifies the nonemptiness and the generic multiplicity-one
assertion explicitly. Proposition~\ref{prop:unram} also handles every
irreducible full unramified induction outside this open set.

\section{An irreducible representation with two periods}

Define the ramified quadratic character
\begin{equation}\label{eq:xi}
 \xi(5^n u)=(-1)^n\left(\frac{\overline u}{5}\right),
 \qquad n\in\Z,\quad u\in\Z_5^\times,
\end{equation}
where the last factor is the quadratic character of $\F_5^\times$.
The unique decomposition $k^\times=5^{\Z}\times\Z_5^\times$ shows
that this defines a smooth character. It is quadratic and nontrivial
on units, and $\xi(5)=-1$.

Let $R=R(1,\xi)$. By Lemma~\ref{lem:quadratic},
\[
 R|_S=V_+\oplus V_-,\qquad V_+\not\simeq V_-.
\]
Its contragredient restricts as
$R^\vee|_S=V_+^\vee\oplus V_-^\vee$. This follows either from
the finite semisimple decomposition or directly from smooth duality:
the center acts through a smooth character, and $ZS$ is open in
$\GL_2(k)$, so smoothness of a functional for $S$ implies smoothness
for $\GL_2(k)$. In the restriction $(R\boxtimes R^\vee)|_G$ define
\begin{equation}\label{eq:Pi}
 \Pi=(V_+\boxtimes V_-^\vee)\oplus
       (V_-\boxtimes V_+^\vee).
\end{equation}

\Needspace{7\baselineskip}
\begin{proposition}\label{prop:counterexample}
The subspace \eqref{eq:Pi} is $G$-stable, is an irreducible admissible
representation of $G$, and satisfies $m_H(\Pi)=2$.
\end{proposition}
\begin{proof}
For $(g_1,g_2)\in G$, the determinant relation and quadraticity give
\[
 \xi(\det g_1)=\xi(\det g_2).
\]
If this common value is $1$, the action preserves each of the two
summands in \eqref{eq:Pi}; if it is $-1$, the action exchanges them,
by Lemma~\ref{lem:quadratic}. Thus $\Pi$ is $G$-stable.

As an $N$-module, $\Pi$ is the direct sum of two nonisomorphic
irreducible modules: their first $S$-factors are nonisomorphic.
Every $N$-submodule is therefore the sum of a subset of these two
summands. The element
\[
 \gamma=(t,t^{-1})\in G
\]
exchanges the summands, since $\xi(\det t)=\xi(5)=-1$ and
$\xi(\det t^{-1})=-1$. A nonzero $G$-submodule must consequently
contain both summands. This proves irreducibility. The ambient
representation $(R\boxtimes R^\vee)|_G$ is a normalized principal
series of $G$, by the same restriction argument as in
\eqref{eq:pi}, now allowing ramified characters. It is admissible;
its subrepresentation $\Pi$ is therefore admissible as well.

Because $\xi(\det t)=-1$, Lemma~\ref{lem:quadratic} also gives
\[
 V_+^t\simeq V_-,\qquad V_-^t\simeq V_+.
\]
Apply Lemma~\ref{lem:period} to the two summands of \eqref{eq:Pi}.
Admissibility identifies $V_\pm$ with their smooth double duals, and
Schur's lemma yields
\begin{align*}
 m_H(\Pi)
 &=\dim\Hom_S(V_+^t,V_-)
   +\dim\Hom_S(V_-^t,V_+)\\
 &=1+1=2.
\end{align*}
Concretely, the two periods can be written as
\[
 \ell_+(v_+\otimes f_-)=f_-(R(t)^{-1}v_+),\qquad
 \ell_-(v_-\otimes f_+)=f_+(R(t)^{-1}v_-),
\]
each extended by zero on the other summand of \eqref{eq:Pi}.
The identity $R(t)^{-1}R(tst^{-1})=R(s)R(t)^{-1}$ verifies
$H$-invariance directly. Both forms are nonzero, and their supports
on the two summands show that they are independent.
\end{proof}

The geometric calculation in Section~1, Propositions~\ref{prop:unram}
and~\ref{prop:generic}, and Proposition~\ref{prop:counterexample}
complete the proof of Theorem~\ref{thm:main}.

\begin{remark}
The conclusion concerns the implication from generic unramified
principal-series multiplicity one to the Gelfand property. It does
not assert that multiplicity one holds on all irreducible subquotients
of reducible principal series, or on generic families in every
Bernstein component.
\end{remark}

\section*{Declaration of generative AI use}
The initial counterexample was obtained with ChatGPT-6 Astra, which
was also used to review the initial output and improve its exposition.
OpenAI Codex was subsequently used to expand the proofs, check
references, and revise the exposition and LaTeX source.
Rui Chen checked the original draft step by step, Jiewen Wang understood the research problem and part of the technical approach, directed a self-developed Codex-based multi-agent system to advance the proof, and optimized the performance of AIGC-assisted writing used in the working process (not for the final manuscript). 

\Needspace{13\baselineskip}
\bibliographystyle{amsplain}
\bibliography{references}
\end{document}